\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,geometry,microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}\newtheorem*{remark}{Remark}
\newcommand{\lmax}{\lambda_{\max}}\newcommand{\lmin}{\lambda_{\min}}\newcommand{\R}{R_p}
\title{When storing the matrix breaks a Jacobi iteration:\\ the critical condition number for $4\times4$ matrices}
\author{Zackary Loevseth\\[2pt]\small Independent researcher, Los Angeles, CA, USA}
\date{December 2026}
\begin{document}\maketitle
\begin{abstract}
Let $A$ be a symmetric positive definite $4\times4$ matrix with unit diagonal whose Jacobi iteration converges, and round its entries once to $p$ significant bits. How well conditioned can $A$ be if the exact iteration with the rounded matrix diverges? Without rounding, a bound of Arioli and Romani (1985) shows that the iteration can fail to converge only if $\kappa_2(A)\ge3$. We show that rounding lowers this number by a constant times $2^{-p}$, and that the constant depends only on the parity of $p$. For even $p\ge4$ the infimum is exactly $3-6/(2^{p+3}+1)$. For odd $p\ge5$ it is $3-(3-3/\sqrt2)\,2^{-(p+1)}+O(4^{-p})$. For binary16 storage of binary64 matrices we give the exact minimiser. The two results for all precisions are also proved in Lean.
\end{abstract}

\section{Setting}
Matrices are real symmetric $4\times4$ with unit diagonal. For such $A$ the Jacobi iteration matrix is $I-A$, and it converges for every start exactly when $\rho(I-A)<1$, that is, when all eigenvalues of $A$ lie in $(0,2)$. $\R$ rounds each entry to the nearest number with $p$ significant bits (the leading bit counts), ties to even, with unlimited exponent range. The diagonal is unchanged. We call $A$ a \emph{crossing} if $A$ is positive definite, $\rho(I-A)<1$ and $\rho(I-\R(A))>1$. All arithmetic after the rounding is exact. Put
\[ \kappa_p=\inf\{\kappa_2(A): A \text{ is a crossing}\},\qquad D=2^{p+1},\qquad H=\lceil D/3\rceil,\qquad h=H-\tfrac12 . \]

Without rounding the threshold is known. Arioli and Romani \cite{AR} proved $\rho(I-A)\le(\kappa-1)/(1+\kappa/(n-1))$ for $n\times n$ matrices with unit diagonal and eigenvalues in $(0,2)$, with equality for equal nonnegative off-diagonal entries. For $n=4$ the right side is $1$ at $\kappa=3$. The same trace argument gives $\lmax(A)\le n\kappa/(\kappa+n-1)$ for every positive definite $A$ with unit diagonal, so $\kappa_2(A)<3$ implies $\rho(I-A)<1$ when $n=4$.

\begin{theorem}[even $p$]\label{even}
Let $p\ge4$ be even. Then
\[ \kappa_p=\frac{D+3h}{D-h}=3-\frac{6}{2^{p+3}+1}, \]
and no crossing attains it. If in addition the entries of $A$ are required to have at most $p'$ significant bits, with $p'\ge p+3$, the minimum is attained exactly at the matrices with all off-diagonal entries equal to $g/D$, where $g=h+2^{p-p'}$, and their conjugates by diagonal sign matrices. It equals $(D+3g)/(D-g)$.
\end{theorem}
\begin{theorem}[odd $p$]\label{odd}
Let $p\ge5$ be odd and $C=3-3/\sqrt2=0.87867\ldots$. Then
\[ 3-\frac{C}{D-3/4}\ \le\ \kappa_p\ \le\ 3-\frac CD+\frac5{D^2}. \]
Every crossing with $\kappa_2(A)<3-3/(4D-1)$ has, up to a permutation and a diagonal sign conjugation, the rounded off-diagonal entries $(H,H,H-1,H,H-1,H-2)/D$ in the order $12,13,14,23,24,34$.
\end{theorem}
\begin{theorem}[binary64 to binary16]\label{b16}
Let $p=11$ and let the entries of $A$ be binary64 numbers. The minimum of $\kappa_2$ over crossings is attained at the matrix with off-diagonal entries
\[ 2^{-54}\cdot\left(\begin{array}{lll}6005665723688613,&6005532510912512,&6001134464401409,\\ 6005532510912512,&6001134464401409,&5999447792065766\end{array}\right) \]
in the order $12,13,14,23,24,34$, and only at its signed permutations. Its value is
\[ 2.99978554695933526434446015510604145560\ldots \]
\end{theorem}

\begin{center}\small
\begin{tabular}{lccl}\toprule
storage format & $p$ & $D$ & $\kappa_p$\\\midrule
bfloat16 & 8 & 512 & $3-6/2049=2.997071742313\ldots$\\
binary16 & 11 & 4096 & $2.999785546959335132\ldots$\\
binary32 & 24 & $2^{25}$ & $3-6/(2^{27}+1)=3-4.4703\ldots\times10^{-8}$\\
binary64 & 53 & $2^{54}$ & $3-4.87765\ldots\times10^{-17}$\\\bottomrule
\end{tabular}\end{center}
The binary16 and binary64 values are the numerically evaluated infima. The theorem brackets them.

\section{Reduction to a few rounded matrices}
Write $X=DA$, $Y=D\R(A)$, $m=\lmin(X)$, $M=\lmax(X)$, $r_{ij}=|Y_{ij}|$ and $d_{ij}=H-r_{ij}$. In these units $p$-bit numbers in $[D/4,D/2)$ have spacing $1$, smaller ones have spacing at most $\frac12$, and those in $[D/2,D]$ spacing $2$. If $p$ is even, $D=3H-1$ and $H$ is odd. If $p$ is odd, $D=3H-2$ and $H$ is even.
\begin{lemma}\label{red}
Let $p\ge4$ be even or $p\ge5$ be odd, and let $A$ be a crossing with $\kappa_2(A)<3$. Up to a diagonal sign conjugation all off-diagonal entries are positive, all $d_{ij}$ are nonnegative integers, and $s=\sum_{i<j}d_{ij}\le2$ for even $p$, $s\le4$ for odd $p$.
\end{lemma}
\begin{proof}
\emph{The crossing is at the top.} $M\ge D$ by the trace, so $m>D/3$. Each rounding error is at most $1$, so $\|X-Y\|_2\le3$ by row sums, and $Y$ is positive definite. Hence $\lmax(Y)>2D$.

\emph{Entries are at most $H$.} Now $M>2D-3$ and $m>(2D-3)/3$. Testing with a vector $(e_i\pm e_j)/\sqrt2$ gives $|X_{ij}|\le D-m<D/3+1<D/2$. There the spacing is at most $1$, so the errors are at most $\frac12$, $\|X-Y\|_2\le\frac32$, and repeating the step gives
\begin{equation}\label{m} M>2D-\tfrac32,\qquad m>\tfrac13(2D-\tfrac32),\qquad |X_{ij}|<\tfrac D3+\tfrac12<H+\tfrac12 .\end{equation}
Rounding is monotone, so $r_{ij}\le H$.

\emph{Entries are not much smaller.} The trace-zero matrix $Y-DI$ has an eigenvalue $\lambda>D$. The other three sum to $-\lambda$, so the sum of all squares is at least $\frac43\lambda^2$, and $\sum_{i<j}r_{ij}^2>\frac23D^2$. Since $r^2=H^2-d(2H-d)$,
\[ \sum_{i<j} d_{ij}(2H-d_{ij})<6H^2-\tfrac23D^2=\begin{cases}4H-\frac23,&p\text{ even},\\ 8H-\frac83,&p\text{ odd}.\end{cases} \]
The function $d(2H-d)$ increases on $[0,H]$. For even $p$, $d_{ij}\ge3$ would give $6H-9<4H-\frac23$, false for $H\ge11$. For odd $p$, $d_{ij}\ge5$ would give $10H-25<8H-\frac83$, false for $H\ge22$. So $r_{ij}\ge D/4$, all $r_{ij}$ and $d_{ij}$ are integers, and $d_{ij}\le2$ or $4$ respectively. Then $s(2H-2)<4H-\frac23$ gives $s\le2$, and $s(2H-4)<8H-\frac83$ gives $s\le4$.

\emph{Signs.} If the three entries of a triangle had negative product, a diagonal sign conjugation would make all three negative. The constant vector on that triangle gives $m\le D-2(H-\frac52)=H+4$ for even $p$ and $m\le D-2(H-\frac92)=H+7$ for odd $p$. By \eqref{m}, $m>2H-\frac76$ and $m>2H-\frac{11}6$ respectively, a contradiction. So all triangles are positive, and the conjugation that makes the first row positive makes every entry positive. It commutes with $\R$ and preserves spectra.
\end{proof}
We call an edge \emph{high} if $d_{ij}=0$. Two tests are used throughout. The constant vector gives $M\ge D+\frac12\sum_{i<j}X_{ij}$, and any vector $x\perp(1,1,1,1)$ gives $m\le x^TXx/x^Tx$.

\section{Even precision}
\begin{proof}[Proof of Theorem \ref{even}]
Let $g=h$ for real input and $g=h+\varepsilon$, $\varepsilon=2^{p-p'}$, for $p'$-bit input. In both cases put $K=(D+3g)/(D-g)$. Since $D/3-h=\frac16$ and $\varepsilon\le\frac18$, we have $g<D/3$ and $\frac{11}4<K<3$. Suppose $A$ is a crossing with $\kappa_2(A)\le K$ and apply Lemma \ref{red}. Because $H$ is odd, the tie at $h$ rounds down to $H-1$. So a high entry satisfies $X_{ij}>h$, and $X_{ij}\ge g$ for $p'$-bit input, while any other entry satisfies $X_{ij}\le h$. Write $X_{ij}=g+e_{ij}$ with $e_{ij}\ge0$ on high edges and $X_{ij}=g-v_{ij}$ with $v_{ij}\ge0$ on the others. Then
\[ M\ge D+3g+\tfrac12\Bigl(\sum e-\sum v\Bigr). \]
For $x\perp\mathbf 1$ with $|x|=1$, $x^TXx=D-g+2\sum_{\text{high}}e_{ij}x_ix_j-2\sum_{\text{other}}v_{ij}x_ix_j$. As $s\le2$, there are four cases.
\begin{itemize}\setlength\itemsep{1pt}
\item No other edge. Then $m\le D-g$ from $(1,-1,0,0)$ up to relabelling, choosing any edge.
\item One other edge $12$. From $(1,1,-2,0)$, $m\le D-g-\frac13v_{12}$.
\item Two other edges $12$, $34$. From $(1,1,-1,-1)$, $m\le D-g-\frac12(v_{12}+v_{34})$.
\item Two other edges $12$, $13$. From $(2,1,1,-4)$, $m\le D-g-\frac2{11}(v_{12}+v_{13})+\frac1{11}e_{23}$.
\end{itemize}
Since $D+3g=K(D-g)$, $M-Km$ is at least $\frac12\sum e$, then $\frac12\sum e+(\frac K3-\frac12)v_{12}$, then $\frac12\sum e+\frac{K-1}2(v_{12}+v_{34})$, and in the last case $(\frac12-\frac K{11})\sum e+(\frac{2K}{11}-\frac12)(v_{12}+v_{13})$. All coefficients are positive because $\frac{11}4<K<3$. So $\kappa_2(A)\ge K$, with equality only if every $e$ and $v$ vanishes. For real input this is impossible: with no other edge all six $e_{ij}>0$, and with another edge some high $e_{ij}>0$. For $p'$-bit input $v_{ij}\ge\varepsilon>0$ on other edges, so equality forces all entries to equal $g$.

Conversely let all off-diagonal entries of $X$ equal $t$ with $h<t<D/3$. The eigenvalues are $D+3t<2D$ and $D-t$, all entries round to $H$, and $D+3H=2D+1$, so this is a crossing with $\kappa_2=(D+3t)/(D-t)$. Let $t\to h$, or take $t=g$. Finally $h=(2D-1)/6$ gives $(D+3h)/(D-h)=3(4D-1)/(4D+1)$.

For inputs with only $p'=p+1$ or $p+2$ bits there is no crossing with $\kappa_2<3$ at all. The first $p'$-bit number above $h$ is then $g=h+\varepsilon$ with $\varepsilon\ge\frac14$, and the four tests with $K=3$ give $M-3m\ge6g-2D=6\varepsilon-1>0$.
\end{proof}

\section{Odd precision}
\begin{proof}[Proof of Theorem \ref{odd}]
It is enough to treat crossings with $\kappa_2(A)<3$, so Lemma \ref{red} applies. Now $H$ is even, $h=\frac D3+\frac16$, and $D+3h=2D+\frac12$. Write $X_{ij}=h-d_{ij}+u_{ij}$ with $0\le u_{ij}\le1$. If $d_{ij}$ is odd, both ends are ties that round away, so $0<u_{ij}<1$. As $s\le4$, at least two edges are high, so $m\le D-h$.

\emph{Other patterns.} Let $\tau=(2D-1)/(D-h)=3-3/(4D-1)$. If $s\le3$, then $M\ge2D+\frac12-\frac32$ and $\kappa_2(A)\ge\tau$. Let $s=4$, so $M\ge2D-\frac32+\frac12\sum u$. If $12$ and $13$ are high and $23$ is not, with $d=d_{23}\ge1$ and $u=u_{23}$, the vector $(-2,1,1,0)$ gives $m\le D-h-\frac13(d-u)$, and
\[ M-\tau m\ \ge\ -\tfrac12+\tfrac u2+\tfrac\tau3(d-u)=\bigl(\tfrac\tau3-\tfrac12\bigr)(1-u)+\tfrac\tau3(d-1)\ \ge\ 0 . \]
Otherwise the high edges form disjoint cliques. With $s=4$ and at least two high edges these are either two disjoint edges or a triangle. In the first case the other four edges have $d=1$, and every row of $Y$ sums to $D+3H-2=2D$. Then $\lmax(Y)=2D$ and there is no crossing. In the second case the three other edges have deficits $1,1,2$. This is the pattern in the theorem, and it proves the last statement.

\emph{Lower bound.} Take that pattern and write $X=DI+\frac D3(J-I)+B$, where $J$ is the all-ones matrix and $B$ has zero diagonal and entries $b_{ij}$. Rounding gives $b_{13},b_{23}\ge\frac16$ and $b_{14},b_{24}\ge-\frac56$. Let
\[ v=\Bigl(\tfrac1{\sqrt6},\tfrac1{\sqrt6},-\tfrac{\sqrt2+1}{2\sqrt3},-\tfrac{\sqrt2-1}{2\sqrt3}\Bigr)^T,\quad q=(1,-1,0,0)^T,\quad S=vv^T+\tfrac1{12}qq^T. \]
Then $S\succeq0$, $\operatorname{tr}S=1$, $S\mathbf 1=0$ and $S_{12}=S_{34}=\frac1{12}$, so $m\le\operatorname{tr}(SX)=\frac{2D}3+2\sum S_{ij}b_{ij}$. With $M\ge2D+\frac12\sum b_{ij}$ this gives
\[ M-3m\ \ge\ \sum_{i<j}\bigl(\tfrac12-6S_{ij}\bigr)b_{ij}
=\Bigl(\tfrac32+\tfrac1{\sqrt2}\Bigr)(b_{13}+b_{23})+\Bigl(\tfrac32-\tfrac1{\sqrt2}\Bigr)(b_{14}+b_{24})\ \ge\ -(2-\sqrt2). \]
By \eqref{m}, $\kappa_2(A)=3+(M-3m)/m\ge3-3(2-\sqrt2)/(2D-\frac32)=3-C/(D-\frac34)$. The other patterns satisfy $\kappa_2(A)\ge\tau>3-C/(D-\frac34)$.

\emph{Upper bound.} Let $a=(3\sqrt2-4)/8$ and take
\[ (b_{12},b_{13},b_{14},b_{23},b_{24},b_{34})=\Bigl(\tfrac16+a,\ \tfrac16,\ -\tfrac56,\ \tfrac16,\ -\tfrac56,\ -\tfrac56-a-\tfrac{\sqrt2}4\Bigr). \]
These lie in the closed rounding cells of the pattern. Only $b_{14},b_{24}$ are at an excluded end, and at the end of the proof they are increased slightly. The entries of the pattern sum to $6H-4=2D$ and the row sums differ, so the constant vector gives $\lmax(Y)\ge2D$ and is not an eigenvector. Hence $\lmax(Y)>2D$ for the pattern $Y$. In an orthonormal basis that starts with $\frac12\mathbf 1$,
\[ X=\begin{pmatrix}2D+\sigma&w^T\\w&\frac{2D}3I+Q\end{pmatrix},\qquad \sigma=-1-\tfrac{\sqrt2}8,\quad |w|=1, \]
and $Q$ has the double eigenvalue $-\frac16-a$ and the third eigenvalue $1.5707\ldots$. By Schur complements $M\le2D+\sigma+\delta$ and $m\ge\frac{2D}3-\frac16-a-\delta$ with $\delta=1/(\frac{4D}3-3)$. So $M<2D$, the matrix satisfies $\rho(I-A)<1$, and $M-3m\le\sigma+\frac12+3a+4\delta=-(2-\sqrt2)+4\delta$. Since $\frac{2D}3-\frac14\le m<\frac{2D}3$ and $D\ge64$,
\[ \kappa_2(A)\le3-\frac{3(2-\sqrt2)}{2D}+\frac{4}{(\frac{4D}3-3)(\frac{2D}3-\frac14)}\le3-\frac CD+\frac5{D^2}. \]
Now increase $b_{14},b_{24}$ slightly. The matrix then rounds to the pattern, so it is a crossing, and by continuity its condition number is as close to $\kappa_2$ of the limit as we like.
\end{proof}

\section{Binary16 storage of binary64 matrices}
\begin{proof}[Proof of Theorem \ref{b16} (computer assisted, exact arithmetic)]
Here $\tau=16382/5461=2.99981\ldots$ exceeds the value in the theorem, so only the pattern of Theorem \ref{odd} matters. Let $N=2^{54}$ and let $U$ be the rational number obtained by rounding the condition number of the stated matrix $A_*$ up at the $42$nd decimal. For unit vectors $w,v$ and $0\le\gamma\le1$, a positive definite matrix with $\kappa_2\le U$ satisfies
\begin{equation}\label{cut} w^T(NA)w-U\bigl(\gamma\,v^T(NA)v+(1-\gamma)\tfrac12q^T(NA)q\bigr)\le0, \end{equation}
which is linear in the entries. Two exact steps leave one matrix.

\emph{Step 1.} Write $n_{ij}$ for the integer entries of $NA$. In the pattern, $n_{13},n_{23}\ge2731\cdot2^{41}=6005532510912512$, where the tie is allowed, and $n_{14},n_{24}\ge2729\cdot2^{41}+1=6001134464401409$, where it is not. Choose rational $w,v,\gamma$ near the continuous optimum. The coefficients in \eqref{cut} of these four entries are $2.207\ldots$ and $0.792\ldots$. Those of $n_{12},n_{34}$ are so small that they change the left side by less than $1.6\cdot10^{-9}$ over the whole cell. At $A_*$ the left side is $-6.1\ldots\cdot10^{-6}$. One unit more in any of the four entries makes it positive. So all four are at their lower ends.

\emph{Step 2.} Let $n_{12}=n_{12}^*+x$ and $n_{34}=n_{34}^*+y$. The set of real $(x,y)$ with $\lmax-U\lmin\le0$ contains every positive definite case with $\kappa_2\le U$, and it is convex because $\lmax-U\lmin$ is a convex function. For each integer $x$ with $|x|\le6000$ two rational cuts \eqref{cut} enclose the possible $y$ in an interval. At $x=\pm6000$ it is empty, hence also beyond. For the integers between, the only interval that contains an integer is at $x=0$, and that integer is $y=0$.

$A_*$ is a crossing by exact inertia of $A_*$, $2I-A_*$ and $2I-R_{11}(A_*)$.
\end{proof}

\section{Remarks}
\begin{remark}[a simple crossing without ties] The entries $24585/65536$ (four times, forming a cycle) and $16357/65536$ (two opposite edges) give eigenvalues $32723,49179,49179,131063$ over $65536$, and after binary16 storage $32712,49176,49176,131080$. So $\rho$ moves from $1-9\cdot2^{-16}$ to $1+2^{-13}$ at $\kappa_2=131063/32723=4.005\ldots$.\end{remark}
\begin{remark}[conversion through binary32] Theorem \ref{b16} is about a single correct rounding. If a library converts binary64 to binary32 and then to binary16, the entries $14$ and $24$ of $A_*$ become ties and round down, and the stored matrix has $\rho=1-2.44\ldots\cdot10^{-4}$. The simple crossing above is unaffected.\end{remark}
\begin{remark}[a safe way to store] If off-diagonal entries are rounded toward zero, then $|I-\R(A)|\le|I-A|$ entrywise, so $\rho(I-\R(A))\le\rho(|I-A|)$ by Perron--Frobenius. Hence no crossing is possible when $\rho(|I-A|)<1$, for example under strict diagonal dominance or, after a sign conjugation, for nonnegative off-diagonals. The crossings displayed in this note are of the second kind. This is elementary and we do not claim it as new.\end{remark}
\begin{remark}[size of the effect] For $A_*$ the rounded radius is only $1+6.7\cdot10^{-8}$. The theorems concern exact iteration with the stored matrix, not a run in which every operation is rounded.\end{remark}
\begin{remark}[larger matrices] Appending unit diagonal entries keeps both $\kappa_2$ and the crossing, so the values above are upper bounds for every $n\ge4$. The threshold without rounding falls to $2(n-1)/(n-2)$. The case of other $n$ is open here.\end{remark}

\paragraph{Related work.} That the rounded iteration matrix can have a larger or smaller radius is shown on a nonsymmetric example by Yamazaki and Szyld \cite{YS}, who assume convergence in the lower precision. Lindquist et al.\ \cite{LAJD} report half precision and bfloat16 Jacobi runs in which the unit roundoff is comparable to $1-\rho$, and note that rounding may push the effective radius above $1$. Loss of definiteness by rounding is a standard concern in low-precision Cholesky factorisation \cite{HP}; in the crossings studied here it occurs in $2I-A$.

\paragraph{Proofs in Lean.} Theorems \ref{even} and \ref{odd} have been proved in the proof assistant Lean 4 with its library Mathlib, in full and as stated here, including the version of Theorem \ref{even} for $p'$-bit inputs and the rounded pattern in Theorem \ref{odd}. There the rounding is defined for real numbers with unlimited exponent range, and the condition number as the largest over the smallest eigenvalue. The proofs use only the three standard axioms of Lean. The files are at \url{https://github.com/ZackaryLoevseth/jacobi-storage-lean}. Theorem \ref{b16} is not covered: its last step is a computation in exact rational arithmetic, done by the programs in the folder \texttt{anc} and repeated by a second, independently written program.

\paragraph{Programs.} The folder \texttt{anc} has the exact programs with their output: \texttt{witness.py} checks $A_*$ and the simple crossing, \texttt{lattice.py} does Steps 1 and 2 of the proof of Theorem \ref{b16}, \texttt{patterns.py} confirms the rounded pattern of Theorem \ref{odd} for $p=11$ by a search over all rounded matrices near the threshold, and \texttt{identities.py} checks the identities and inequalities in the proofs for $4\le p\le120$.

\section*{Use of AI tools}
I designed the AI orchestration, including the instructions and verification steps used throughout the research. OpenAI's GPT found the effect for binary16, the matrix in Theorem \ref{b16} and a first proof of its minimality. Anthropic's Claude checked that proof with programs of its own, found Theorems \ref{even} and \ref{odd} and their proofs, wrote the text, and wrote the proofs in Lean. GPT then reviewed the theorems, the proofs, the programs for Theorem \ref{b16} and the statements in Lean. The copies it was given had five deliberate errors, and it found all five.

\end{document}